\documentclass[11pt,letterpaper]{article}

\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{graphicx}
\usepackage{float}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{24,64,120}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}

\title{\textbf{A Geometric Interpretation of the Local Prime Terms\\ in the Guinand--Weil Explicit Formula via Blaschke Circles}}
\author{Ryan Hackbarth\\\texttt{hackbarthr16@hanover.edu}}
\date{December 2, 2026}

\begin{document}
\maketitle

\begin{abstract}
In the Guinand--Weil explicit formula for the Riemann zeta function $\zeta(s)$, each prime $p$ contributes a non-Archimedean local functional whose critical-line density is given by $w_p(b) = -\frac{1}{\pi}\operatorname{Re}\!\left(\frac{\ln p}{p^{1/2+ib}-1}\right)$. While this density is classically understood through Tate's local $p$-adic gamma factor, periodic-orbit sums, and the unit-disk Poisson kernel, its asymmetric wave profile is rarely interpreted through conformal circle geometry. In this expository note, we show that $w_p(b)$ arises directly from the phase derivative (boundary Jacobian) $\Phi'_p(\theta)$ of the origin-centered base-$p$ Blaschke circle $S_p\!\left(\tfrac{1}{2}+ib\right) = \frac{1 - p^{-1/2-ib}}{1 - p^{1/2-ib}}$ introduced in earlier studies of normalized Dirichlet eta terms. Specifically, $w_p(b) = \frac{\ln p}{2\pi}\big(1 - \Phi'_p(b\ln p)\big)$ measures the exact deviation of $S_p$ from uniform rotation. This identification provides a direct geometric explanation for the zero-mean, broad positive, and sharp negative features of the local prime weights, illustrates how constructive interference of angular-compression intervals ($\Phi'_p < 1$) isolates the nontrivial zeros of $\zeta(s)$, and unifies the explicit-formula prime weights with the same Blaschke phase derivative governing critical-line circle geometry, elliptic arc-length collapse, and $O(k)$ polynomial root-finding across the zeta-derived curve hierarchy \cite{Hackbarth2026a,Hackbarth2026b,Hackbarth2026c}.
\end{abstract}


\section{Introduction}

The Guinand--Weil explicit formula expresses a duality between the nontrivial zeros $\rho = \tfrac{1}{2} + i\gamma$ of the Riemann zeta function $\zeta(s)$ and the prime powers $p^k$ \cite{Guinand1948,Weil1952}. For an even, smooth, rapidly decaying test function $h(b)$ with Fourier transform $\hat{h}(u) = \int_{-\infty}^{\infty} h(b)\,e^{-ibu}\,db$, each prime $p$ enters the explicit formula through a local functional $W_p(h)$ that is usually written in the frequency domain as an infinite sum over prime powers $k \ge 1$. Pulling that sum back to the critical line $s = \tfrac{1}{2} + ib$ turns $W_p(h)$ into a single integral $\int_{-\infty}^{\infty} h(b)\,w_p(b)\,db$ against a periodic real weight
\[
w_p(b) := -\frac{1}{\pi}\operatorname{Re}\!\left(\frac{\ln p}{p^{\frac{1}{2}+ib} - 1}\right).
\]

Analytically, the weight $w_p(b)$ is classical: it is the logarithmic derivative of Tate's local $p$-adic gamma factor \cite{Tate1950,Burnol1998}, a shifted Poisson kernel on the unit disk, and the secondary density governing the distribution of zeta zeros modulo $\frac{2\pi}{\ln p}$ \cite{FordZaharescu2005,FordSoundararajanZaharescu2009}. The purpose of this note is not to claim new analytic bounds on the zeros of $\zeta(s)$, but to present a self-contained geometric interpretation of $w_p(b)$ rooted in the boundary distortion of a single origin-centered circle per prime.

In \cite{Hackbarth2026a,Hackbarth2026b}, distributing the Euler normalizing prefactor $(1 - p^{1-s})^{-1}$ across the generalized Dirichlet eta series $\eta_p(s) = (1 - p^{1-s})\zeta(s)$ produced a family of base-$p$ algebraic curves anchored by the paired ratio $S_p(s) = \frac{1 - p^{-s}}{1 - p^{1-s}}$. On the critical line $s = \tfrac{1}{2} + ib$, $S_p$ traces an origin-centered Blaschke circle of radius $p^{-1/2}$ with boundary Jacobian (angular stretching factor) $\Phi'_p(\theta) = \frac{p - 1}{p + 1 - 2\sqrt{p}\cos\theta}$ ($\theta = b\ln p$). Here we show that the logarithmic derivative of $S_p(s)$ on $\operatorname{Re}(s) = \tfrac{1}{2}$ identifies Weil's local prime weight directly as the deviation from uniform rotation,
\[
w_p(b) = \frac{\ln p}{2\pi}\Big(1 - \Phi'_p(b\ln p)\Big),
\]
and we trace how this exact same phase derivative $\Phi'_p(\theta)$ unifies the explicit formula with the local algebraic curve geometry and fast root-finding developed in \cite{Hackbarth2026a,Hackbarth2026b,Hackbarth2026c}.

\section{\texorpdfstring{Base-$p$}{Base-p} Blaschke Circles and Boundary Distortion}

For any prime $p$, the simple pole of $\zeta(s)$ at $s = 1$ is canceled by the $p$-periodic Dirichlet eta series
\[
\eta_p(s) := \big(1 - p^{1-s}\big)\zeta(s) = \sum_{n=1}^{\infty}\frac{c_p(n)}{n^s}, \qquad
c_p(n) := \begin{cases} +1, & p \nmid n, \\ -(p-1), & p \mid n, \end{cases}
\]
which converges conditionally for $\operatorname{Re}(s) > 0$. Distributing the normalizing prefactor into each term gives $\zeta(s) = \sum_{n=1}^{\infty} t_{p,n}(s)$ with $t_{p,n}(s) := \frac{c_p(n)}{(1 - p^{1-s})n^s}$. Pairing the first non-multiple ($n = 1$) and the first multiple ($n = p$) defines the base-$p$ circle anchor \cite{Hackbarth2026a,Hackbarth2026b}:
\begin{equation}\label{eq:Sp}
S_p(s) := t_{p,1}(s) + \frac{1}{p-1}\,t_{p,p}(s) = \frac{1 - p^{-s}}{1 - p^{1-s}}.
\end{equation}
Along any vertical line $s = a + ib$ ($a \neq 1$), $S_p(a+ib)$ traces a circle in $\mathbb{C}$, and $a = \tfrac{1}{2}$ is the unique abscissa at which this circle is centered at the origin $(0,0)$.

\begin{proposition}[Critical-Line Blaschke Parametrization and Phase Derivative]\label{prop:blaschke}
Let $s = \tfrac{1}{2} + ib$ with $b \in \mathbb{R}$, and set $\theta = b\ln p$. Define the universal Blaschke phase
\[
\alpha_p(\theta) := \arctan\!\left(\frac{\sin\theta}{\sqrt{p} - \cos\theta}\right) \in \left(-\frac{\pi}{2}, \frac{\pi}{2}\right),
\]
and the total circle angle $\Phi_p(\theta) := \theta + 2\alpha_p(\theta)$. Then:
\begin{enumerate}
\item $S_p\!\left(\tfrac{1}{2} + ib\right) = -\frac{1}{\sqrt{p}}\,e^{i\Phi_p(\theta)}$, tracing a circle of constant radius $p^{-1/2}$ centered at $(0,0)$.
\item The phase derivative (boundary Jacobian) of $S_p$ with respect to $\theta$ is the unit-disk Poisson kernel at radius $r = p^{-1/2}$:
\begin{equation}\label{eq:Phi_prime}
\Phi'_p(\theta) := \frac{d\Phi_p}{d\theta} = 1 + 2\alpha'_p(\theta) = \frac{p - 1}{p + 1 - 2\sqrt{p}\cos\theta} > 0.
\end{equation}
\item $\Phi'_p(\theta)$ has average value $1$ over $[0, 2\pi]$, attains its maximum $\Phi'_p(0) = \frac{\sqrt{p}+1}{\sqrt{p}-1} > 1$ at $\theta \equiv 0 \pmod{2\pi}$, and attains its minimum $\Phi'_p(\pi) = \frac{\sqrt{p}-1}{\sqrt{p}+1} < 1$ at $\theta \equiv \pi \pmod{2\pi}$.
\end{enumerate}
\end{proposition}

\begin{proof}
Setting $z = e^{-i\theta}$, we have
\[
S_p\!\left(\frac{1}{2} + ib\right) = \frac{1 - p^{-1/2}z}{1 - \sqrt{p}\,z} = \frac{1}{\sqrt{p}}\,\frac{\sqrt{p} - z}{1 - \sqrt{p}\,z}.
\]
Let $w := \sqrt{p} - z = (\sqrt{p} - \cos\theta) + i\sin\theta$, whose argument is $\alpha_p(\theta)$. Since $1 - \sqrt{p}\,z = -z(\sqrt{p} - \bar{z}) = -e^{-i\theta}\bar{w}$, we obtain
\[
S_p\!\left(\frac{1}{2} + ib\right) = -\frac{1}{\sqrt{p}}\,e^{i\theta}\,\frac{w}{\bar{w}} = -\frac{1}{\sqrt{p}}\,e^{i(\theta + 2\alpha_p(\theta))} = -\frac{1}{\sqrt{p}}\,e^{i\Phi_p(\theta)}.
\]
Differentiating $\alpha_p(\theta) = \operatorname{Im}\ln(\sqrt{p} - e^{-i\theta})$ gives
\[
\alpha'_p(\theta) = \operatorname{Re}\!\left(\frac{e^{-i\theta}}{\sqrt{p} - e^{-i\theta}}\right) = \frac{\sqrt{p}\cos\theta - 1}{p + 1 - 2\sqrt{p}\cos\theta},
\]
and therefore $\Phi'_p(\theta) = 1 + 2\alpha'_p(\theta) = \frac{p - 1}{p + 1 - 2\sqrt{p}\cos\theta}$. Because $\Phi_p(\theta + 2\pi) = \Phi_p(\theta) + 2\pi$, the mean of $\Phi'_p$ over one period is $1$. The extrema follow immediately from $\cos\theta \in [-1, 1]$.
\end{proof}

Geometrically, as the degree-$1$ Blaschke map $e^{-i\theta} \mapsto S_p\!\left(\tfrac{1}{2}+ib\right)$ wraps the unit circle once onto the circle of radius $p^{-1/2}$, its boundary Jacobian $\Phi'_p(\theta)$ partitions each period into two contrasting regimes:
\begin{itemize}
\item \textbf{Angular stretching} ($\Phi'_p(\theta) > 1$, near $\theta \equiv 0 \pmod{2\pi}$): The denominator $1 - \sqrt{p}\,e^{-i\theta}$ attains its minimum modulus, stretching input arcs (reaching $\Phi'_2(0) = 3 + 2\sqrt{2} \approx 5.828$ at $p = 2$) and driving the deviation $1 - \Phi'_p(\theta)$ negative.
\item \textbf{Angular compression} ($\Phi'_p(\theta) < 1$, near $\theta \equiv \pi \pmod{2\pi}$): The denominator attains its maximum modulus, compressing input arcs (dropping to $\Phi'_2(\pi) = 3 - 2\sqrt{2} \approx 0.172$ at $p = 2$) and keeping the deviation $1 - \Phi'_p(\theta)$ positive.
\end{itemize}

\section{Local Prime Terms in the Guinand--Weil Explicit Formula}

Let $h : \mathbb{R} \to \mathbb{C}$ be an even, smooth function decaying rapidly enough that its Fourier transform $\hat{h}(u) = \int_{-\infty}^{\infty} h(b)\,e^{-ibu}\,db$ satisfies the standard admissibility conditions of Weil's explicit formula \cite{Guinand1948,Weil1952} (for instance, any Gaussian combination $h(b) = e^{-a(b - t_0)^2} + e^{-a(b + t_0)^2}$ with $a > 0$). Summing over the nontrivial zeros $\rho = \tfrac{1}{2} + i\gamma$ of $\zeta(s)$ (where $\gamma \in \mathbb{C}$ if the Riemann Hypothesis is not assumed), the Guinand--Weil explicit formula reads
\begin{equation}\label{eq:weil}
\sum_{\rho = \frac{1}{2}+i\gamma} h(\gamma) = B(h) + \sum_{p\text{ prime}} W_p(h),
\end{equation}
where the smooth Archimedean and pole baseline is
\[
B(h) := h\!\left(\frac{i}{2}\right) + h\!\left(-\frac{i}{2}\right) - \frac{\ln\pi}{2\pi}\,\hat{h}(0) + \frac{1}{2\pi}\int_{-\infty}^{\infty} h(b)\,\operatorname{Re}\psi\!\left(\frac{1}{4} + \frac{ib}{2}\right)db,
\]
with $\psi = \Gamma'/\Gamma$ the digamma function, and each finite prime $p$ contributes the local prime term
\begin{equation}\label{eq:Wp_freq}
W_p(h) := -\frac{1}{2\pi}\sum_{k=1}^{\infty}\frac{\ln p}{p^{k/2}}\Big(\hat{h}(k\ln p) + \hat{h}(-k\ln p)\Big).
\end{equation}
Because $h$ is even, $\hat{h}(k\ln p) + \hat{h}(-k\ln p) = 2\int_{-\infty}^{\infty} h(b)\cos(k b\ln p)\,db$. Interchanging the sum and integral (justified by absolute convergence since $p^{-k/2} \le 2^{-k/2}$ and $h \in L^1(\mathbb{R})$) expresses $W_p(h)$ as a single critical-line integral:
\begin{equation}\label{eq:Wp_crit}
W_p(h) = \int_{-\infty}^{\infty} h(b)\,w_p(b)\,db, \qquad
w_p(b) := -\frac{\ln p}{\pi}\sum_{k=1}^{\infty}\frac{\cos(k b\ln p)}{p^{k/2}} = -\frac{1}{\pi}\operatorname{Re}\!\left(\frac{\ln p}{p^{\frac{1}{2}+ib} - 1}\right).
\end{equation}
We now establish the exact algebraic hinge connecting $w_p(b)$ to the Blaschke circle $S_p$.

\begin{theorem}[Blaschke Boundary-Distortion Representation of Local Prime Terms]\label{thm:main}
For every prime $p$ and every $b \in \mathbb{R}$, the local prime weight $w_p(b)$ in the Guinand--Weil explicit formula satisfies
\begin{equation}\label{eq:wp_thm}
w_p(b) = \frac{\ln p}{2\pi}\Big(1 - \Phi'_p(b\ln p)\Big) = -\frac{1}{\pi}\frac{d}{db}\big[\alpha_p(b\ln p)\big].
\end{equation}
Consequently, for any admissible even test function $h$, the local prime term $W_p(h)$ admits the equivalent critical-line representations
\begin{equation}\label{eq:Wp_thm}
W_p(h) = \frac{\ln p}{2\pi}\int_{-\infty}^{\infty} h(b)\,\Big(1 - \Phi'_p(b\ln p)\Big)\,db = \frac{1}{\pi}\int_{-\infty}^{\infty} h'(b)\,\alpha_p(b\ln p)\,db.
\end{equation}
\end{theorem}

\begin{proof}
Taking the logarithmic derivative of $S_p(s) = \frac{1 - p^{-s}}{1 - p^{1-s}}$ directly yields
\[
\frac{S'_p(s)}{S_p(s)} = \frac{p^{-s}\ln p}{1 - p^{-s}} - \frac{p^{1-s}\ln p}{1 - p^{1-s}} = \frac{\ln p}{p^s - 1} + \ln p + \frac{\ln p}{p^{1-s} - 1}.
\]
Evaluating on the critical line $s = \tfrac{1}{2} + ib$, where $1 - s = \tfrac{1}{2} - ib = \bar{s}$, combines the first and third terms into twice their common real part:
\begin{equation}\label{eq:logd_euler}
\frac{S'_p(\tfrac{1}{2}+ib)}{S_p(\tfrac{1}{2}+ib)} = \ln p + 2\operatorname{Re}\!\left(\frac{\ln p}{p^{\frac{1}{2}+ib} - 1}\right).
\end{equation}
On the other hand, by Proposition~\ref{prop:blaschke}, $S_p(\tfrac{1}{2}+ib) = -p^{-1/2}e^{i\Phi_p(b\ln p)}$ has constant modulus, so differentiating its logarithm with respect to $b$ gives
\begin{equation}\label{eq:logd_polar}
i\,\frac{S'_p(\tfrac{1}{2}+ib)}{S_p(\tfrac{1}{2}+ib)} = \frac{d}{db}\ln S_p\!\left(\frac{1}{2}+ib\right) = i(\ln p)\,\Phi'_p(b\ln p).
\end{equation}
Equating \eqref{eq:logd_euler} and \eqref{eq:logd_polar}, rearranging, and dividing by $2\pi$ yields
\[
w_p(b) = -\frac{1}{\pi}\operatorname{Re}\!\left(\frac{\ln p}{p^{\frac{1}{2}+ib} - 1}\right) = \frac{\ln p}{2\pi}\Big(1 - \Phi'_p(b\ln p)\Big).
\]
Since $\Phi'_p(\theta) = 1 + 2\alpha'_p(\theta)$, we have $\frac{\ln p}{2\pi}(1 - \Phi'_p(b\ln p)) = -\frac{\ln p}{\pi}\alpha'_p(b\ln p) = -\frac{1}{\pi}\frac{d}{db}[\alpha_p(b\ln p)]$, proving \eqref{eq:wp_thm}. Substituting \eqref{eq:wp_thm} into \eqref{eq:Wp_crit} gives the first equality in \eqref{eq:Wp_thm}, and integrating by parts once (using the rapid decay of $h(b)$ as $|b| \to \infty$ and boundedness of $\alpha_p$) yields the second equality.
\end{proof}

\begin{remark}[Link to Tate's Local $p$-adic Gamma Factor]\label{rem:tate}
In Burnol's critical-line formulation of the explicit formula \cite{Burnol1998,Burnol2004} (reciprocal to the convention $\rho_p(s) = \Gamma_p(s)^{-1}$ in Tate's thesis \cite{Tate1950}), the local $p$-adic gamma factor is defined as the Euler-factor ratio $\Gamma_p(s) := \frac{1 - p^{s-1}}{1 - p^{-s}}$. Comparing with \eqref{eq:Sp} gives the exact identity
\[
\Gamma_p(s)\,S_p(s) = -p^{s-1}, \qquad \Gamma_p\!\left(\frac{1}{2}+ib\right) = e^{-2i\alpha_p(b\ln p)}.
\]
Thus $S_p(s)$ is, up to the linear phase factor $-p^{s-1}$, the reciprocal of $\Gamma_p(s)$, and $2\alpha_p(b\ln p)$ is its exact critical-line scattering phase.
\end{remark}

\section{Geometric Interpretation and Numerical Illustration}

In abstract notation, $w_p(b) = -\frac{1}{\pi}\operatorname{Re}\!\left(\frac{\ln p}{p^{1/2+ib}-1}\right)$ is a rational trigonometric function whose asymmetry and zero mean must be verified algebraically. Theorem~\ref{thm:main} translates every qualitative feature of $w_p(b)$ directly into the boundary distortion of the Blaschke circle $S_p(\tfrac{1}{2}+ib)$ (Table~\ref{tab:dictionary}).

\begin{table}[htbp]
\centering
\caption{Geometric dictionary translating features of the local prime weight $w_p(b)$ into Blaschke circle boundary distortion.}
\label{tab:dictionary}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.31\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Feature of $w_p(b)$} & \textbf{Abstract Analytic View} & \textbf{Blaschke Circle Distortion} \\
\midrule
Zero average over a period & Each $\cos(k b\ln p)$ integrates to $0$. & A degree-$1$ circle map covers $2\pi$ in output angle per $2\pi$ of input, forcing mean Jacobian $1$; stretching and compression balance identically. \\
Broad positive interval near $\theta = \pi$ & $-\operatorname{Re}\!\big((\sqrt{p}\,e^{i\theta}-1)^{-1}\big) > 0$ over a wide interval around $\pi$. & The map compresses arcs ($\Phi'_p < 1$) across a wide interval, keeping the deviation $1 - \Phi'_p$ positive. \\
Sharp negative extremum near $\theta = 0$ & Denominator $\sqrt{p}\,e^{i\theta} - 1$ passes close to $0$. & The map stretches arcs sharply ($\Phi'_p \gg 1$) over a narrow interval, driving $1 - \Phi'_p$ steeply negative. \\
Dominance of small primes & Geometric decay $p^{-k/2}$ in Fourier series. & As $p \to \infty$, $\Phi'_p(\theta) \to 1$; large-prime circles approach uniform rotation, so $1 - \Phi'_p \to 0$. \\
\bottomrule
\end{tabularx}
\end{table}

To observe this mechanism numerically, fix a localized Gaussian probe centered at $\pm t_0$,
\[
h_{t_0}(b) := e^{-a(b - t_0)^2} + e^{-a(b + t_0)^2}, \qquad a = 0.8.
\]
When $t_0$ coincides with the imaginary part $\gamma_n$ of a nontrivial zero, the left-hand side of \eqref{eq:weil} peaks near $2.0$ (counting the conjugate pair $\pm\gamma_n$), whereas away from zeros it sits near $0.0$. Figure~\ref{fig:interference} illustrates the superposition of the individual prime angular-distortion waves $1 - \Phi'_p(b\ln p)$ alongside the resulting summed explicit formula $B(h_{t_0}) + \sum_{p \le 100} W_p(h_{t_0})$ for $a = 0.8$. Because $\hat{h}_{t_0}(k\ln p) \propto e^{-(k\ln p)^2/(4a)}$ decays rapidly with $p$, summing over the first $25$ primes ($p \le 100$) already reproduces the zero peaks of height $2.0$ at $\gamma_1 \approx 14.135$, $\gamma_2 \approx 21.022$, and $\gamma_3 \approx 25.011$ and the near-zero valley at $b = 17.50$ to within $0.002$.

\begin{figure}[H]
\centering
\includegraphics[width=0.92\textwidth]{fig1_constructive_interference.png}
\caption{Constructive interference of the prime Blaschke distortion waves $1 - \Phi'_p(b\ln p)$ for $p \in \{2, 3, 5, 7\}$ and the resulting summed Guinand--Weil explicit formula ($p \le 100$, $a = 0.8$), isolating peaks of height $2.0$ at $\gamma_1 \approx 14.13$, $\gamma_2 \approx 21.02$, and $\gamma_3 \approx 25.01$ while canceling the baseline at $b = 17.50$.}
\label{fig:interference}
\end{figure}

Geometrically, nontrivial zeros occur at the resonant heights $b = \gamma$ where the Blaschke circles $S_p(\tfrac{1}{2}+ib)$ simultaneously occupy their angular-compression intervals ($\Phi'_p < 1$, so $1 - \Phi'_p > 0$), lifting the smooth baseline $B(h_{t_0})$ to a peak; conversely, the zero-free intervals between zeros are carved out where small primes enter their angular-stretching intervals ($\Phi'_p > 1$, so $1 - \Phi'_p < 0$) and cancel $B(h_{t_0})$ toward zero.

\section{Unifying Role of \texorpdfstring{$\Phi'_p(\theta)$}{Phi'\_p(theta)} Across Zeta-Derived Plane Curves}

A notable feature of Theorem~\ref{thm:main} is that the exact same Blaschke phase derivative $\Phi'_p(\theta)$---previously encountered in the study of normalized Dirichlet eta curves \cite{Hackbarth2026a,Hackbarth2026b,Hackbarth2026c}---governs four distinct phenomena across local curve geometry and global explicit-formula analysis:

\begin{enumerate}
\item \textbf{Critical-line circle centering and off-line rosette unraveling \cite{Hackbarth2026a,Hackbarth2026b}:} Weighting the non-power terms of $\eta_p(s)$ by $S_p(s)$ produces concentric origin-centered circles uniquely on $\operatorname{Re}(s) = \tfrac{1}{2}$, where $\Phi'_p(\theta)$ measures the boundary distortion of the added circle $C_{p,k} = p^{-ks}S_p(s)$ at each step of the pure-power tower $t_{p,p^{k+1}} = t_{p,p^k} + (p-1)p^{-ks}S_p(s)$. Moving off $a = \tfrac{1}{2}$ shifts $S_p$ off-center and unravels every non-power circle into a two-dimensional annular rosette.

\item \textbf{Genus-$1$ elliptic arc-length collapse \cite{Hackbarth2026a,Hackbarth2026b}:} Although the pure-power curves $t_{p,p^k}(\tfrac{1}{2}+ib)$ have algebraic degree $2k$, their arc-length integrands share the denominator $p + 1 - 2\sqrt{p}\cos\theta = (p-1)/\Phi'_p(\theta)$. Because $\Phi'_p(\theta)$ is a unit-circle Blaschke Jacobian, every perimeter collapses onto a genus-$1$ complete elliptic integral ($K$ and $\Pi$), yielding the $\Gamma(\tfrac{1}{4})$ lemniscate perimeter at $p = 2, k = 2$ and the exact pointwise isometric twin pairs $(t_8, t_{16})$ and $(t_{3,9}, t_{3,27})$.

\item \textbf{$O(k)$ Blaschke-phase root-finding for $Q_{q,k}(W) = 0$ \cite{Hackbarth2026c}:} Setting $\operatorname{Re}(t_{q,q^k}) = 0$ produces the degree-$k$ crossing polynomials $Q_{q,k}(W) = 0$. Unwrapping $W \leftrightarrow \theta$ converts $Q_{q,k}(W) = 0$ into the monotonic phase equation $\psi_{q,k}(\theta) := (k-1)\theta - \alpha_q(\theta) = \big(m - \tfrac{1}{2}\big)\pi$. Its derivative is the exact affine function
\[
\psi'_{q,k}(\theta) = (k - 1) - \alpha'_q(\theta) = \left(k - \frac{1}{2}\right) - \frac{1}{2}\Phi'_q(\theta),
\]
so $\Phi'_q(\theta)$ directly governs both the fixed-point contraction rate $\frac{|\Phi'_q(\theta) - 1|}{2(k - 1)}$ and the Newton slope of the $O(k)$ root-finder.

\item \textbf{Local prime weights in the Guinand--Weil explicit formula (Theorem~\ref{thm:main}):} Taking the deviation $1 - \Phi'_p(b\ln p)$ from uniform rotation scaled by $\frac{\ln p}{2\pi}$ recovers the exact critical-line prime weight $w_p(b)$ of Weil's explicit formula.
\end{enumerate}

\section{Literature Context and Scope}

To situate this exposition accurately within analytic number theory, we note that the underlying analytic identities in Section~3 are classical. Writing the prime-side terms of the explicit formula as critical-line integrals against the logarithmic derivative of Tate's local gamma factor $\Gamma_p(s)$ was developed systematically by Burnol \cite{Burnol1998,Burnol2004}. In the study of the distribution of zeta zeros modulo $\frac{2\pi}{\ln p}$, building on Landau's exponential sum \cite{Landau1911}, Ford and Zaharescu \cite{FordZaharescu2005} and Ford, Soundararajan, and Zaharescu \cite{FordSoundararajanZaharescu2009} showed that the secondary density deviation of $\big\{\frac{\gamma\ln p}{2\pi}\big\}$ away from uniformity is given by precisely $w_p(b) = -\frac{\ln p}{\pi}\operatorname{Re}\!\big((\sqrt{p}\,e^{i\theta}-1)^{-1}\big)$, exhibiting a shortage near $\theta = 0$ and a surplus around $\theta = \pi$. Similarly, plotting the constructive interference of the prime cosine waves to reconstruct spikes at the zeta zeros is a standard centerpiece of the semiclassical periodic-orbit analogy \cite{BerryKeating2017}.

The contribution of the present note is strictly expository and unifying: it does not produce new analytic bounds on $\zeta(s)$ or simplify Weil's positivity criterion, which remains governed by the global coupling of all primes. Rather, it demonstrates that the elementary base-$p$ circle pairing $S_p(s) = t_{p,1}(s) + \frac{1}{p-1}\,t_{p,p}(s)$ lands directly on $-p^{s-1}/\Gamma_p(s)$, allowing the classical local prime weights of the Guinand--Weil explicit formula to be read geometrically as boundary-distortion deviations from uniform rotation on the very same Blaschke circles that organize the local zeta-derived curve hierarchy.

{\raggedright

}

\end{document}